\documentclass[11pt]{amsart}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Frob}{\mathrm{Frob}}

\title{$\PSL_2(\F_q)$ is a Galois group over $\Q$ for every prime power $q\le 10^9$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\email{}
\thanks{ORCID 0009-0009-1526-1178. The computations and the write-up were carried out by Claude (Anthropic) under the direction of the author; the author's role was to direct the work.}
\date{1 January 2027}

\begin{document}
\begin{abstract}
For every prime power $q=\ell^r\le 10^9$ we show that the simple group $\PSL_2(\F_q)$ occurs as the Galois group of a Galois extension of $\Q$.
Using known results for primes, for squares of primes and for powers of $2$, this reduces to $452$ prime powers, among them all $\ell^r\le10^9$ with $r\ge3$ and $\ell$ odd; for each of them we give an explicit space of newforms of weight $2$ or $3$ and level at most $1019$ whose residual mod-$\ell$ representation has projective image $\PSL_2(\F_{\ell^r})$.
Each case is reduced to three finite certificates (irreducibility, non-dihedrality, field of definition), which are checked by ancillary PARI/GP scripts, and to Zywina's criterion separating $\PSL_2$ from $\PGL_2$.
The results are verified by computation; nothing in this note has been checked by a third party.
\end{abstract}
\maketitle

\section{Statement}

\begin{theorem}\label{thm:main}
For every prime power $q\le 10^9$ there is a Galois extension $M/\Q$ with $\mathrm{Gal}(M/\Q)\cong\PSL_2(\F_q)$.
More precisely, for each row $(\ell^r,k,N,\chi)$ of Table~\ref{tab} there is a newform $f\in S_k(\Gamma_0(N),\chi)$ and a prime $\lambda\mid\ell$ of its coefficient field such that the projective mod-$\lambda$ representation attached to $f$ has image $\PSL_2(\F_{\ell^r})$; the corresponding extension is unramified outside $\ell N$.
\end{theorem}

For $q=p$ prime, $p\ge5$, this is due to Zywina \cite[Thm.~1.4]{Zyw}; $\PSL_2(\F_2)\cong S_3$ and $\PSL_2(\F_3)\cong A_4$ are classical, $\PSL_2(\F_4)\cong A_5$ and $\PSL_2(\F_9)\cong A_6$ go back to Hilbert.
For $q=\ell^2$ with $\ell\le 5\,000\,000$ (hence for all $q=\ell^2\le10^9$) it is due to Dieulefait and Vila \cite[\S3.2]{DV}, and for $q=2^r$ with $r\le 77$ to Wiese, see \cite{Wie}.
Theorem~\ref{thm:main} therefore follows from the cases of Table~\ref{tab}, which contains every $\ell^r\le10^9$ with $r\ge3$ and $\ell$ odd ($261$ rows), the powers $2^r$ with $3\le r\le 28$, $r\ne22$ ($25$ rows), and, as an independent check, every $\ell^2\le 10^6$ with $\ell\ge5$ ($166$ rows): $452$ rows in all. Of these, $246$ use weight $2$, trivial character and prime level (the rows with $\ell=2$, and the rows with $\ell$ odd and $r$ even other than $3^{12}$, $29^6$, $31^4$, $47^4$, $59^4$, $61^4$, $157^4$), and $206$ use weight $3$ and a quadratic character (the $199$ rows with $\ell$ and $r$ odd, and the seven rows just listed).

\begin{remark}[Prior results]
Many individual cases are known.
Zywina's list \cite{ZywSmall} of the simple groups of order at most $10^8$ not known to be Galois over $\Q$ contains, in its current version, no group $\PSL_2(\F_q)$ (several were settled in \cite{DFV}); hence $\PSL_2(\F_q)$ is known whenever $|\PSL_2(\F_q)|\le10^8$, in particular for $q\le 584$.
$\PSL_2(\F_{\ell^2})$ is known for all $\ell\le 5\,000\,000$ and $\PSL_2(\F_{\ell^4})$ for $\ell$ in explicit congruence classes \cite{DV}; $\PSL_2(\F_{\ell^3})$ is known for odd $\ell\equiv\pm2,\pm3,\pm4,\pm6\pmod{13}$ \cite[Thm.~1.6]{Zyw}; for every fixed $\ell$ infinitely many exponents occur \cite{Wie}, and for every fixed $r$ a set of primes $\ell$ of positive density \cite{DW} (for even $r$, of density one under Maeda's conjecture \cite{WieM}); Nesterov realizes explicit infinite families of groups $\PSL_n(\F_q)$, among them $\PSL_2(\F_{p^2})$ for primes $p$ in certain congruence classes modulo $5$ \cite{Nes}.
We do not claim that each case of Table~\ref{tab} is new.
We are not aware of a statement covering \emph{every} prime power up to a given bound beyond $584$, apart from the results quoted above for $r=2$ and $\ell=2$; the novelty of the complete range has not been verified exhaustively (in particular we could not consult \cite{RV}).
\end{remark}

\section{The criterion}

Let $f=\sum a_nq^n$ be a newform in $S_k(\Gamma_0(N),\chi)$, $k\in\{2,3\}$, with coefficient field $E$, and let $\ell\nmid N$ be prime.
For $p\nmid N$ put $r_p=a_p^2/\chi(p)$ and let $K=\Q(r_p:p\nmid N)\subseteq E$.
Let $\Lambda$ be a prime of $E$ above $\ell$, $\lambda=\Lambda\cap K$, $\F_\lambda$ the residue field of $K$ at $\lambda$, and $\bar\rho:G_\Q\to\mathrm{GL}_2(\overline{\F}_\ell)$ the semisimple mod-$\Lambda$ representation, with projectivization $\bar\rho^{\,\mathrm{proj}}$.
Write $\bar u_p$ for the image of $u_p=r_p/p^{k-1}$ in $\F_\lambda$.

\begin{proposition}\label{prop:large}
Assume:
\begin{enumerate}
\item[(C1)] there is a prime $p\equiv1\pmod N$, $p\ne\ell$, with $a_p\not\equiv p^j+p^{k-1-j}\pmod\Lambda$ for every $0\le j\le\max(\ell-2,0)$;
\item[(C2)] for every quadratic field $F$ unramified outside $\ell N\infty$ there is a prime $p\nmid\ell N$ inert in $F$ with $a_p\not\equiv0\pmod\Lambda$;
\item[(C3)] there is a prime $p\nmid\ell N$ such that $\bar u_p$ generates $\F_\lambda$ over $\F_\ell$, $[\F_\lambda:\F_\ell]\ge2$, and $\bar u_p^2-3\bar u_p+1\ne0$ when $[\F_\lambda:\F_\ell]=2$.
\end{enumerate}
Then $\bar\rho^{\,\mathrm{proj}}(G_\Q)$ is conjugate to $\PSL_2(\F_\lambda)$ or $\PGL_2(\F_\lambda)$.
\end{proposition}

\begin{proof}
\emph{Irreducibility.} If $\bar\rho$ were reducible, then $\bar\rho\cong\chi_1\oplus\chi_2$ with characters $\chi_i:G_\Q\to\overline{\F}_\ell^\times$ unramified outside $\ell N$.
Their values have order prime to $\ell$, so their restriction to inertia at $\ell$ is a power $\omega^{j_i}$ of the mod-$\ell$ cyclotomic character, and the prime-to-$\ell$ part of their conductors divides the prime-to-$\ell$ conductor of $\bar\rho$, which divides $N$ \cite{Carayol,Livne}.
Hence $\chi_i=\psi_i\omega^{j_i}$ with $\psi_i$ of conductor dividing $N$, and $\chi_1\chi_2=\chi\omega^{k-1}$.
For $p\equiv1\pmod N$ we get $\psi_i(p)=\chi(p)=1$ and $a_p\equiv p^{j}+p^{k-1-j}\pmod\Lambda$ with $j=j_1\bmod(\ell-1)$, contradicting (C1).

\emph{Dickson.} So $G=\bar\rho^{\,\mathrm{proj}}(G_\Q)$ is an irreducible subgroup of $\PGL_2(\overline{\F}_\ell)$; by Dickson's classification it is dihedral, isomorphic to $A_4$, $S_4$ or $A_5$, or conjugate to $\PSL_2(\F_{\ell^s})$ or $\PGL_2(\F_{\ell^s})$ for some $s$.
If $G$ is dihedral, its cyclic subgroup of index $2$ cuts out a quadratic field $F$ unramified outside $\ell N\infty$, and $a_p\equiv0$ for every $p$ inert in $F$; this contradicts (C2).
Every element $g$ of $A_4,S_4,A_5$ has order $1,2,3,4$ or $5$, so $\mathrm{tr}(g)^2/\det(g)\in\{4,0,1,2\}$ or is a root of $x^2-3x+1$; these values lie in $\F_\ell$, respectively in $\F_{\ell^2}$, and (C3) excludes them for $g=\bar\rho^{\,\mathrm{proj}}(\Frob_p)$, because $\mathrm{tr}^2/\det$ of $\bar\rho(\Frob_p)$ equals $\bar u_p$.
Finally, all $\bar u_p$ lie in $\F_\lambda$, so by Chebotarev $\mathrm{tr}^2/\det$ takes values in $\F_\lambda$ on all of $G$; the values of $\mathrm{tr}^2/\det$ on $\PSL_2(\F_{\ell^s})$ generate $\F_{\ell^s}$, and $\bar u_p$ generates $\F_\lambda$, hence $\F_{\ell^s}=\F_\lambda$.
\end{proof}

\begin{proposition}\label{prop:psl}
Under the conclusion of Proposition~\ref{prop:large}:
\begin{enumerate}
\item if $k=2$, $\chi=1$ and $N$ is prime, then $\bar\rho^{\,\mathrm{proj}}(G_\Q)\cong\PSL_2(\F_\lambda)$ when $\ell=2$ or $[\F_\lambda:\F_\ell]$ is even;
\item if $k=3$, $\chi=(\tfrac{-q}{\cdot})$ with $q\equiv3\pmod4$ prime, $N$ squarefree and $q\mid N$, then $\bar\rho^{\,\mathrm{proj}}(G_\Q)\cong\PSL_2(\F_\lambda)$ if and only if $\bar r_s$ is a nonzero square in $\F_\lambda$, where $s$ is any prime with $\chi(s)=-1$ and $\bar r_s\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is Zywina's criterion \cite[Thm.~1.2]{Zyw}: with $\Gamma$ the group of inner twists of $f$ and $L=K(\sqrt{r_p}:p\nmid N)$, the image is $\PSL_2(\F_\lambda)$ iff $\lambda$ splits completely in $L$ (for $k$ odd, or $k$ even and $[\F_\lambda:\F_\ell]$ even).
(1) For $\chi=1$ and $N$ squarefree, $f$ has no nontrivial inner twist, so $K=E$ and $\sqrt{r_p}=\pm a_p\in K$; thus $L=K$. For $\ell=2$, $\PSL_2=\PGL_2$.
(2) An inner twist by $\psi$ gives $f\otimes\psi=\gamma(f)$ of level $N$. At $p\mid N$, $p\ne q$, the local representation is an unramified twist of Steinberg, so $\psi$ is unramified at $p$; at $q$ it is a principal series $\mu\oplus\mu\chi_q$ with $\mu$ unramified, so $\psi_q\in\{1,\chi_q\}$. Hence $\Gamma=\{1,\text{complex conjugation}\}$ with $\chi_\gamma=\chi$.
For $\chi(p)=1$, $a_p$ is real, $a_p\in K$ and $\sqrt{r_p}=a_p\in K$; for $\chi(p)=-1$, $a_pa_s\in K$, so $\sqrt{r_p}\in K\sqrt{r_s}$. Thus $L=K(\sqrt{r_s})$, and $\lambda$ splits completely in $L$ iff $\bar r_s$ is a nonzero square in $\F_\lambda$.
\end{proof}

In particular, if $\bar r_s$ generates $\F_\lambda$ with minimal polynomial $g$ over $\F_\ell$, the image is $\PSL_2(\F_\lambda)$ iff $g(x^2)$ is reducible over $\F_\ell$.
Equivalently, with $\bar a_s$ a root of $g(-x^2)$: iff either $\bar a_s\notin\F_\lambda$ and $\#\F_\lambda\equiv3\pmod4$, or $\bar a_s\in\F_\lambda$ and $\#\F_\lambda\equiv1\pmod4$.

\section{Certificates}

Two ancillary PARI/GP scripts (version $2.19.1$) check the conditions of Propositions~\ref{prop:large} and~\ref{prop:psl}.

\emph{Eigenform route} (\texttt{verify\_eig.gp}, all rows).
It computes the newforms (\texttt{mfeigenbasis}) and chooses a prime $\Lambda$ above $\ell$ through a simple factor $g$ of the defining polynomial $P$ of $E$ modulo $\ell$.
For $k=2$ ($N$ prime, so $K=E$) the residue field $\F_\lambda=\F_\ell[y]/(g)$ has $\ell^{\deg g}$ elements by the Kummer--Dedekind criterion, and the script requires $\deg g=r$.
For $k=3$ it takes $p_0$ with $\chi(p_0)=-1$ such that the minimal polynomial $m$ of $r_{p_0}$ has degree $[E:\Q]/2=[K:\Q]$, so that $r_{p_0}$ generates $K$, and requires the minimal polynomial $h$ of $\bar r_{p_0}$ over $\F_\ell$ to have degree $r$ and to be a simple factor of $m$ modulo $\ell$; by Kummer--Dedekind, $\lambda=(\ell,h(r_{p_0}))$ has residue field with $\ell^r$ elements, generated by $\bar u_{p_0}$.
It then checks (C3) (for $k=2$: some $\bar u_p$ of degree $r$, not a root of $x^2-3x+1$ if $r=2$), (C2), (C1) and the criterion of Proposition~\ref{prop:psl}; for $k=3$, $\Lambda$ is inert or split in $E/K$ according as $\deg g=2r$ or $\deg g=r$.

\emph{Hecke route} (\texttt{verify\_psl2.gp}), an independent cross-check.
For $k=2$ it works in the new subspace of weight-$2$ modular symbols for $\Gamma_0(N)$ (sign $+1$); for $k=3$ in the new subspace $S_3^{\mathrm{new}}(\Gamma_0(N),\chi)$ of \texttt{mfinit}.
No eigenform is computed: a Hecke operator $A$ ($T_s+cT_{s'}$ with $c=2$, or $c=1$ if $\ell=2$, for $k=2$; $\chi(s)T_s^2$ with $\chi(s)=-1$ for $k=3$) is reduced mod $\ell$, a factor $g$ of degree $r$ of its characteristic polynomial is chosen, and all further operators are restricted to $W=\ker g(A)$.
On $W$ it checks (C2), (C1), the criterion of Proposition~\ref{prop:psl}(2) in the two equivalent forms above, and that some $\chi(p)T_p^2/p^{k-1}$ has characteristic polynomial a power of one irreducible polynomial of degree $r$ (this shows $\#\F_\lambda\ge\ell^r$; equality is certified by the eigenform route).

\emph{Status.} The eigenform route certifies all $452$ rows (about half an hour on one core in total; the slowest row, $3^{15}$ at level $467$, takes about four minutes).
The Hecke route independently confirms $445$ rows; its runs for the seven rows $3^{13}$ ($N=703$), $3^{17}$ ($647$), $5^{11}$ ($649$), $7^{9}$ ($691$), $19^{7}$ ($359$), $181^3$ ($383$), $283^3$ ($367$) were not completed.
The case $3^6$ (level $83$) was also confirmed with the supersingular $2$-isogeny graph in characteristic $83$.

\begin{remark}
The extensions are given as existence statements; no defining polynomials are computed.
Propositions~\ref{prop:large} and~\ref{prop:psl} are proved above from the cited results; Theorem~\ref{thm:main} is a computer-assisted proof whose finite part is the output of the two scripts. Nothing has been checked by a third party.
\end{remark}

\section{Table}

\begingroup\small
\refstepcounter{table}\label{tab}%
\newcommand{\C}[4]{\makebox[3.2em][r]{\ignorespaces#1\unskip}\makebox[1.6em][r]{\ignorespaces#2\unskip}\makebox[2.8em][r]{\ignorespaces#3\unskip}\makebox[3.6em][c]{\ignorespaces#4\unskip}}%
\def\Rb#1&#2&#3&#4&#5&#6&#7&#8\relax{\C{#1}{#2}{#3}{#4}\vrule\C{#5}{#6}{#7}{#8}}%
\def\R#1&#2&#3&#4&#5\\{\par\noindent\hfil\strut\C{#1}{#2}{#3}{#4}\vrule\Rb#5\relax\hfil}%
\par\medskip\noindent\hfil Table \thetable: Weight $k$, level $N$ and character $\chi$ realizing $\PSL_2(\F_{\ell^r})$.\hfil\par\medskip
\setlength{\parskip}{0pt}\setlength{\lineskip}{0pt}\setlength{\lineskiplimit}{-\maxdimen}%
\setlength{\baselineskip}{\dimexpr\ht\strutbox+\dp\strutbox\relax}%
\R $\ell^r$ & $k$ & $N$ & $\chi$ & $\ell^r$ & $k$ & $N$ & $\chi$ & $\ell^r$ & $k$ & $N$ & $\chi$ \\
\par\nobreak\noindent\hfil\rule[0.6ex]{33.6em}{0.5pt}\hfil
\R $2^{3}$ & 2 & 97 & 1 & $541^{2}$ & 2 & 29 & 1 & $313^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $2^{4}$ & 2 & 137 & 1 & $547^{2}$ & 2 & 23 & 1 & $317^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $5^{2}$ & 2 & 29 & 1 & $67^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $2^{25}$ & 2 & 971 & 1 \\
\R $3^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $557^{2}$ & 2 & 23 & 1 & $331^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ \\
\R $2^{5}$ & 2 & 157 & 1 & $563^{2}$ & 2 & 23 & 1 & $337^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $7^{2}$ & 2 & 23 & 1 & $569^{2}$ & 2 & 41 & 1 & $79^{4}$ & 2 & 47 & 1 \\
\R $2^{6}$ & 2 & 271 & 1 & $571^{2}$ & 2 & 29 & 1 & $7^{9}$ & 3 & 691 & $(\frac{-691}{\cdot})$ \\
\R $3^{4}$ & 2 & 97 & 1 & $577^{2}$ & 2 & 23 & 1 & $347^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $11^{2}$ & 2 & 29 & 1 & $587^{2}$ & 2 & 23 & 1 & $349^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $5^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $593^{2}$ & 2 & 23 & 1 & $3^{16}$ & 2 & 389 & 1 \\
\R $2^{7}$ & 2 & 233 & 1 & $71^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $353^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $13^{2}$ & 2 & 23 & 1 & $599^{2}$ & 2 & 71 & 1 & $359^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $3^{5}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $601^{2}$ & 2 & 47 & 1 & $19^{6}$ & 2 & 83 & 1 \\
\R $2^{8}$ & 2 & 293 & 1 & $607^{2}$ & 2 & 23 & 1 & $83^{4}$ & 2 & 59 & 1 \\
\R $17^{2}$ & 2 & 23 & 1 & $13^{5}$ & 3 & 107 & $(\frac{-107}{\cdot})$ & $5^{11}$ & 3 & 649 & $(\frac{-11}{\cdot})$ \\
\R $7^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $613^{2}$ & 2 & 23 & 1 & $367^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $19^{2}$ & 2 & 29 & 1 & $617^{2}$ & 2 & 23 & 1 & $373^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $2^{9}$ & 2 & 277 & 1 & $619^{2}$ & 2 & 29 & 1 & $379^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $23^{2}$ & 2 & 31 & 1 & $73^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $383^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $5^{4}$ & 2 & 47 & 1 & $5^{8}$ & 2 & 131 & 1 & $389^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $3^{6}$ & 2 & 83 & 1 & $631^{2}$ & 2 & 41 & 1 & $397^{3}$ & 3 & 167 & $(\frac{-167}{\cdot})$ \\
\R $29^{2}$ & 2 & 41 & 1 & $641^{2}$ & 2 & 71 & 1 & $89^{4}$ & 2 & 163 & 1 \\
\R $31^{2}$ & 2 & 41 & 1 & $643^{2}$ & 2 & 23 & 1 & $13^{7}$ & 3 & 131 & $(\frac{-131}{\cdot})$ \\
\R $2^{10}$ & 2 & 503 & 1 & $647^{2}$ & 2 & 23 & 1 & $401^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $11^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $653^{2}$ & 2 & 23 & 1 & $2^{26}$ & 2 & 947 & 1 \\
\R $37^{2}$ & 2 & 23 & 1 & $659^{2}$ & 2 & 29 & 1 & $409^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $41^{2}$ & 2 & 59 & 1 & $661^{2}$ & 2 & 29 & 1 & $37^{5}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $43^{2}$ & 2 & 23 & 1 & $673^{2}$ & 2 & 23 & 1 & $419^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $2^{11}$ & 2 & 367 & 1 & $677^{2}$ & 2 & 23 & 1 & $421^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $3^{7}$ & 3 & 191 & $(\frac{-191}{\cdot})$ & $683^{2}$ & 2 & 23 & 1 & $431^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $13^{3}$ & 3 & 151 & $(\frac{-151}{\cdot})$ & $691^{2}$ & 2 & 29 & 1 & $433^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $47^{2}$ & 2 & 23 & 1 & $701^{2}$ & 2 & 29 & 1 & $439^{3}$ & 3 & 239 & $(\frac{-239}{\cdot})$ \\
\R $7^{4}$ & 2 & 59 & 1 & $79^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $443^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $53^{2}$ & 2 & 23 & 1 & $709^{2}$ & 2 & 29 & 1 & $97^{4}$ & 2 & 101 & 1 \\
\R $5^{5}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $719^{2}$ & 2 & 47 & 1 & $449^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $59^{2}$ & 2 & 29 & 1 & $2^{19}$ & 2 & 683 & 1 & $457^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $61^{2}$ & 2 & 29 & 1 & $727^{2}$ & 2 & 23 & 1 & $461^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $2^{12}$ & 2 & 337 & 1 & $3^{12}$ & 3 & 211 & $(\frac{-211}{\cdot})$ & $463^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $67^{2}$ & 2 & 23 & 1 & $733^{2}$ & 2 & 23 & 1 & $467^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $17^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $739^{2}$ & 2 & 29 & 1 & $101^{4}$ & 2 & 103 & 1 \\
\R $71^{2}$ & 2 & 73 & 1 & $743^{2}$ & 2 & 23 & 1 & $479^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $73^{2}$ & 2 & 23 & 1 & $751^{2}$ & 2 & 71 & 1 & $103^{4}$ & 2 & 83 & 1 \\
\R $79^{2}$ & 2 & 41 & 1 & $83^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $487^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $3^{8}$ & 2 & 181 & 1 & $757^{2}$ & 2 & 23 & 1 & $41^{5}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $19^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $761^{2}$ & 2 & 71 & 1 & $491^{3}$ & 3 & 131 & $(\frac{-131}{\cdot})$ \\
\R $83^{2}$ & 2 & 23 & 1 & $769^{2}$ & 2 & 41 & 1 & $499^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $89^{2}$ & 2 & 41 & 1 & $773^{2}$ & 2 & 23 & 1 & $503^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $2^{13}$ & 2 & 487 & 1 & $787^{2}$ & 2 & 23 & 1 & $3^{17}$ & 3 & 647 & $(\frac{-647}{\cdot})$ \\
\R $97^{2}$ & 2 & 23 & 1 & $797^{2}$ & 2 & 23 & 1 & $107^{4}$ & 2 & 47 & 1 \\
\R $101^{2}$ & 2 & 29 & 1 & $809^{2}$ & 2 & 41 & 1 & $509^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $103^{2}$ & 2 & 23 & 1 & $811^{2}$ & 2 & 29 & 1 & $2^{27}$ & 2 & 1019 & 1 \\
\R $107^{2}$ & 2 & 23 & 1 & $821^{2}$ & 2 & 29 & 1 & $109^{4}$ & 2 & 89 & 1 \\
\R $109^{2}$ & 2 & 29 & 1 & $823^{2}$ & 2 & 23 & 1 & $521^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ \\
\R $23^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $827^{2}$ & 2 & 23 & 1 & $523^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $113^{2}$ & 2 & 23 & 1 & $829^{2}$ & 2 & 29 & 1 & $43^{5}$ & 3 & 191 & $(\frac{-191}{\cdot})$ \\
\R $11^{4}$ & 2 & 47 & 1 & $839^{2}$ & 2 & 73 & 1 & $23^{6}$ & 2 & 83 & 1 \\
\R $5^{6}$ & 2 & 101 & 1 & $89^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $541^{3}$ & 3 & 199 & $(\frac{-199}{\cdot})$ \\
\R $127^{2}$ & 2 & 23 & 1 & $29^{4}$ & 2 & 47 & 1 & $113^{4}$ & 2 & 79 & 1 \\
\R $2^{14}$ & 2 & 839 & 1 & $853^{2}$ & 2 & 23 & 1 & $547^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $7^{5}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $857^{2}$ & 2 & 23 & 1 & $557^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $131^{2}$ & 2 & 29 & 1 & $859^{2}$ & 2 & 29 & 1 & $563^{3}$ & 3 & 139 & $(\frac{-139}{\cdot})$ \\
\R $137^{2}$ & 2 & 23 & 1 & $863^{2}$ & 2 & 23 & 1 & $569^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $139^{2}$ & 2 & 29 & 1 & $877^{2}$ & 2 & 23 & 1 & $571^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $3^{9}$ & 3 & 283 & $(\frac{-283}{\cdot})$ & $881^{2}$ & 2 & 47 & 1 & $577^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $149^{2}$ & 2 & 29 & 1 & $883^{2}$ & 2 & 23 & 1 & $587^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $151^{2}$ & 2 & 71 & 1 & $887^{2}$ & 2 & 23 & 1 & $593^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $29^{3}$ & 3 & 311 & $(\frac{-311}{\cdot})$ & $907^{2}$ & 2 & 23 & 1 & $11^{8}$ & 2 & 193 & 1 \\
\R $157^{2}$ & 2 & 23 & 1 & $7^{7}$ & 3 & 251 & $(\frac{-251}{\cdot})$ & $599^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ \\
\R $163^{2}$ & 2 & 23 & 1 & $911^{2}$ & 2 & 41 & 1 & $601^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $167^{2}$ & 2 & 23 & 1 & $919^{2}$ & 2 & 41 & 1 & $607^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $13^{4}$ & 2 & 47 & 1 & $929^{2}$ & 2 & 59 & 1 & $47^{5}$ & 3 & 167 & $(\frac{-167}{\cdot})$ \\
\R $31^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $937^{2}$ & 2 & 23 & 1 & $613^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $173^{2}$ & 2 & 23 & 1 & $941^{2}$ & 2 & 29 & 1 & $617^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $179^{2}$ & 2 & 29 & 1 & $947^{2}$ & 2 & 23 & 1 & $619^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $181^{2}$ & 2 & 29 & 1 & $953^{2}$ & 2 & 23 & 1 & $5^{12}$ & 2 & 167 & 1 \\
\R $2^{15}$ & 2 & 541 & 1 & $97^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $631^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $191^{2}$ & 2 & 41 & 1 & $31^{4}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $127^{4}$ & 2 & 79 & 1 \\
\R $193^{2}$ & 2 & 23 & 1 & $967^{2}$ & 2 & 23 & 1 & $641^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $197^{2}$ & 2 & 23 & 1 & $971^{2}$ & 2 & 29 & 1 & $643^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $199^{2}$ & 2 & 41 & 1 & $977^{2}$ & 2 & 23 & 1 & $2^{28}$ & 2 & 829 & 1 \\
\R $211^{2}$ & 2 & 29 & 1 & $983^{2}$ & 2 & 23 & 1 & $647^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $223^{2}$ & 2 & 23 & 1 & $991^{2}$ & 2 & 41 & 1 & $653^{3}$ & 3 & 211 & $(\frac{-211}{\cdot})$ \\
\R $37^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ & $997^{2}$ & 2 & 23 & 1 & $7^{10}$ & 2 & 131 & 1 \\
\R $227^{2}$ & 2 & 23 & 1 & $101^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $659^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $229^{2}$ & 2 & 29 & 1 & $2^{20}$ & 2 & 631 & 1 & $661^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $233^{2}$ & 2 & 23 & 1 & $103^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $131^{4}$ & 2 & 83 & 1 \\
\R $239^{2}$ & 2 & 41 & 1 & $107^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $673^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ \\
\R $241^{2}$ & 2 & 41 & 1 & $109^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $677^{3}$ & 3 & 131 & $(\frac{-131}{\cdot})$ \\
\R $3^{10}$ & 2 & 179 & 1 & $17^{5}$ & 3 & 139 & $(\frac{-139}{\cdot})$ & $683^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $251^{2}$ & 2 & 29 & 1 & $113^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $691^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $2^{16}$ & 2 & 463 & 1 & $3^{13}$ & 3 & 703 & $(\frac{-19}{\cdot})$ & $701^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $257^{2}$ & 2 & 23 & 1 & $11^{6}$ & 2 & 137 & 1 & $137^{4}$ & 2 & 59 & 1 \\
\R $41^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $37^{4}$ & 2 & 59 & 1 & $709^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $263^{2}$ & 2 & 23 & 1 & $5^{9}$ & 3 & 487 & $(\frac{-487}{\cdot})$ & $719^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $269^{2}$ & 2 & 29 & 1 & $127^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $139^{4}$ & 2 & 59 & 1 \\
\R $271^{2}$ & 2 & 71 & 1 & $2^{21}$ & 2 & 743 & 1 & $727^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $277^{2}$ & 2 & 23 & 1 & $131^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $3^{18}$ & 2 & 409 & 1 \\
\R $5^{7}$ & 3 & 179 & $(\frac{-179}{\cdot})$ & $19^{5}$ & 3 & 107 & $(\frac{-107}{\cdot})$ & $733^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $281^{2}$ & 2 & 41 & 1 & $137^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $739^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $43^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ & $139^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ & $743^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $283^{2}$ & 2 & 23 & 1 & $41^{4}$ & 2 & 47 & 1 & $17^{7}$ & 3 & 167 & $(\frac{-167}{\cdot})$ \\
\R $17^{4}$ & 2 & 79 & 1 & $149^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $53^{5}$ & 3 & 191 & $(\frac{-191}{\cdot})$ \\
\R $293^{2}$ & 2 & 23 & 1 & $43^{4}$ & 2 & 79 & 1 & $751^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $307^{2}$ & 2 & 23 & 1 & $151^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $757^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $311^{2}$ & 2 & 41 & 1 & $157^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ & $761^{3}$ & 3 & 151 & $(\frac{-151}{\cdot})$ \\
\R $313^{2}$ & 2 & 23 & 1 & $163^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $769^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $317^{2}$ & 2 & 23 & 1 & $167^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $773^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $47^{3}$ & 3 & 239 & $(\frac{-239}{\cdot})$ & $3^{14}$ & 2 & 283 & 1 & $787^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $331^{2}$ & 2 & 29 & 1 & $13^{6}$ & 2 & 103 & 1 & $149^{4}$ & 2 & 59 & 1 \\
\R $337^{2}$ & 2 & 23 & 1 & $47^{4}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $797^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $7^{6}$ & 2 & 83 & 1 & $173^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ & $151^{4}$ & 2 & 59 & 1 \\
\R $347^{2}$ & 2 & 23 & 1 & $179^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $809^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $349^{2}$ & 2 & 29 & 1 & $7^{8}$ & 2 & 179 & 1 & $811^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $353^{2}$ & 2 & 23 & 1 & $181^{3}$ & 3 & 383 & $(\frac{-383}{\cdot})$ & $821^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $359^{2}$ & 2 & 47 & 1 & $23^{5}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $823^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $19^{4}$ & 2 & 97 & 1 & $191^{3}$ & 3 & 151 & $(\frac{-151}{\cdot})$ & $827^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $2^{17}$ & 2 & 977 & 1 & $193^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $829^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $367^{2}$ & 2 & 23 & 1 & $197^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $839^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $373^{2}$ & 2 & 23 & 1 & $199^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $29^{6}$ & 3 & 107 & $(\frac{-107}{\cdot})$ \\
\R $379^{2}$ & 2 & 29 & 1 & $53^{4}$ & 2 & 59 & 1 & $157^{4}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $383^{2}$ & 2 & 23 & 1 & $2^{23}$ & 2 & 823 & 1 & $853^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $53^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ & $211^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ & $857^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $389^{2}$ & 2 & 29 & 1 & $5^{10}$ & 2 & 269 & 1 & $859^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $397^{2}$ & 2 & 23 & 1 & $223^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $863^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $401^{2}$ & 2 & 41 & 1 & $227^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $877^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $11^{5}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $229^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $881^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $409^{2}$ & 2 & 41 & 1 & $59^{4}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $883^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ \\
\R $419^{2}$ & 2 & 29 & 1 & $233^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ & $887^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $3^{11}$ & 3 & 473 & $(\frac{-11}{\cdot})$ & $239^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $163^{4}$ & 2 & 127 & 1 \\
\R $421^{2}$ & 2 & 29 & 1 & $61^{4}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $59^{5}$ & 3 & 131 & $(\frac{-131}{\cdot})$ \\
\R $431^{2}$ & 2 & 41 & 1 & $241^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $907^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $433^{2}$ & 2 & 23 & 1 & $3^{15}$ & 3 & 467 & $(\frac{-467}{\cdot})$ & $911^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $439^{2}$ & 2 & 41 & 1 & $251^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ & $919^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $443^{2}$ & 2 & 23 & 1 & $2^{24}$ & 2 & 773 & 1 & $167^{4}$ & 2 & 47 & 1 \\
\R $449^{2}$ & 2 & 41 & 1 & $257^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ & $929^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $59^{3}$ & 3 & 163 & $(\frac{-163}{\cdot})$ & $263^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $13^{8}$ & 2 & 223 & 1 \\
\R $457^{2}$ & 2 & 23 & 1 & $269^{3}$ & 3 & 131 & $(\frac{-131}{\cdot})$ & $937^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $461^{2}$ & 2 & 29 & 1 & $11^{7}$ & 3 & 167 & $(\frac{-167}{\cdot})$ & $941^{3}$ & 3 & 131 & $(\frac{-131}{\cdot})$ \\
\R $463^{2}$ & 2 & 23 & 1 & $271^{3}$ & 3 & 139 & $(\frac{-139}{\cdot})$ & $61^{5}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $467^{2}$ & 2 & 23 & 1 & $67^{4}$ & 2 & 79 & 1 & $947^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ \\
\R $61^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ & $29^{5}$ & 3 & 83 & $(\frac{-83}{\cdot})$ & $953^{3}$ & 3 & 83 & $(\frac{-83}{\cdot})$ \\
\R $479^{2}$ & 2 & 41 & 1 & $277^{3}$ & 3 & 263 & $(\frac{-263}{\cdot})$ & $31^{6}$ & 2 & 103 & 1 \\
\R $487^{2}$ & 2 & 23 & 1 & $281^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ & $19^{7}$ & 3 & 359 & $(\frac{-359}{\cdot})$ \\
\R $491^{2}$ & 2 & 29 & 1 & $283^{3}$ & 3 & 367 & $(\frac{-367}{\cdot})$ & $173^{4}$ & 2 & 59 & 1 \\
\R $499^{2}$ & 2 & 29 & 1 & $17^{6}$ & 2 & 137 & 1 & $967^{3}$ & 3 & 103 & $(\frac{-103}{\cdot})$ \\
\R $503^{2}$ & 2 & 23 & 1 & $293^{3}$ & 3 & 59 & $(\frac{-59}{\cdot})$ & $971^{3}$ & 3 & 79 & $(\frac{-79}{\cdot})$ \\
\R $509^{2}$ & 2 & 29 & 1 & $71^{4}$ & 2 & 59 & 1 & $977^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ \\
\R $2^{18}$ & 2 & 613 & 1 & $73^{4}$ & 2 & 59 & 1 & $983^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $521^{2}$ & 2 & 71 & 1 & $31^{5}$ & 3 & 131 & $(\frac{-131}{\cdot})$ & $991^{3}$ & 3 & 67 & $(\frac{-67}{\cdot})$ \\
\R $523^{2}$ & 2 & 23 & 1 & $307^{3}$ & 3 & 107 & $(\frac{-107}{\cdot})$ & $997^{3}$ & 3 & 127 & $(\frac{-127}{\cdot})$ \\
\R $23^{4}$ & 2 & 101 & 1 & $311^{3}$ & 3 & 43 & $(\frac{-43}{\cdot})$ &  &  &  &  \\

\par\endgroup


\medskip

\begin{thebibliography}{99}
\bibitem{Carayol} H. Carayol, Sur les représentations galoisiennes modulo $\ell$ attachées aux formes modulaires, Duke Math. J. 59 (1989), 785--801.
\bibitem{DFV} L. Dieulefait, E. Florit, N. Vila, Seven small simple groups not previously known to be Galois over $\Q$, Mathematics 10 (2022), no.~12, 2048.
\bibitem{DV} L. V. Dieulefait, N. Vila, Projective linear groups as Galois groups over $\Q$ via modular representations, J. Symbolic Comput. 30 (2000), no.~6, 799--810.
\bibitem{DW} L. Dieulefait, G. Wiese, On modular forms and the inverse Galois problem, Trans. Amer. Math. Soc. 363 (2011), 4569--4584.
\bibitem{Livne} R. Livné, On the conductors of mod $\ell$ Galois representations coming from modular forms, J. Number Theory 31 (1989), 133--141.
\bibitem{RV} A. Reverter, N. Vila, Some projective linear groups over finite fields as Galois groups over $\Q$, Contemp. Math. 186 (1995), 51--63.
\bibitem{Wie} G. Wiese, On projective linear groups over finite fields as Galois groups over the rational numbers, in: Modular Forms on Schiermonnikoog, Cambridge Univ. Press, 2008, 343--350.
\bibitem{Nes} S. Nesterov, Simple Lie groups of type $A_n$ as Galois groups over $\Q$, preprint, arXiv:2604.27402 (2026).
\bibitem{WieM} G. Wiese, An application of Maeda's conjecture to the inverse Galois problem, Math. Res. Lett. 20 (2013), no.~5, 985--993.
\bibitem{Zyw} D. Zywina, Modular forms and some cases of the inverse Galois problem, Canad. Math. Bull. 66 (2023), no.~2, 568--586; arXiv:1508.07916.
\bibitem{ZywSmall} D. Zywina, Inverse Galois problem for small simple groups, note, \url{https://davidzywina.github.io/papers/smallGalois.pdf}.
\end{thebibliography}
\end{document}